\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr,hyperref}
\definecolor{ink}{HTML}{18334B}\definecolor{teal}{HTML}{006660}
\hypersetup{colorlinks=true,urlcolor=teal,linkcolor=teal,citecolor=teal,pdfauthor={Daniel Cahill},pdftitle={Unbounded periods in powers of a cubic Pisot base}}
\newtheorem{thm}{Theorem}
\newcommand{\Z}{\mathbb Z}
\newcommand{\sect}[1]{\section*{\color{ink}#1}}
\newcommand{\R}{\mathbb R}
\newcommand{\tr}{\mathcal L}
\begin{document}
\thispagestyle{plain}
\noindent{\small\color{teal}\textbf{Numeration systems}\hfill 30 December 2026}\par
\vspace{4pt}\hrule\vspace{13pt}
{\raggedright\LARGE\bfseries\color{ink}Unbounded periods in powers of a cubic Pisot base\par}
\medskip\noindent Daniel Cahill
\begin{abstract}
Let $x$ be the largest zero of $X^3-3X^2+1$. The greedy expansions of the fixed input $x-2$ in bases $x^n$ are eventually periodic, but their least periods are unbounded on every tail of the sequence of exponents. This disproves Conjecture 1 of Akiyama and Hichri with degree three and denominator one. The proof uses the three real embeddings and finite differences.
\end{abstract}
\sect{1. Statement and arithmetic}
Akiyama and Hichri \cite[Conjecture 1]{AH} ask for a constant $C(d,q)$ bounding the periods in base $\beta^n$ for every $y\in q^{-1}\Z[\beta]\cap[0,1]$ once $n\ge n_0(\beta,q)$, where $\beta$ is a Pisot number of degree $d$. For a base $B>1$ and $0\le y<1$ put
\[
 x_0=y,\qquad d_j=\lfloor Bx_j\rfloor,\qquad x_{j+1}=Bx_j-d_j\quad(j\ge0).
\]
We call $p>0$ an eventual period if $d_{k+p+j}=d_{k+j}$ for some $k\ge0$ and all $j\ge0$.
\begin{thm}
Let $f(X)=X^3-3X^2+1$ and let $x$ be its largest root. For $y=x-2$ and every $n\ge1$ the greedy expansion in base $x^n$ has an eventual period. For all integers $M,N\ge1$ there is $n\ge N$ for which no $1\le p\le M$ is an eventual period.
\end{thm}
The signs of $f$ at $2.87$ and $2.88$ are opposite. For the root $x$ between them put
\[
 b=2+2x-x^2,\qquad c=1-3x+x^2.
\]
Reduction using $f(x)=0$ gives $f(t)=(t-x)(t-b)(t-c)$, and $z\mapsto 2+2z-z^2$ cycles $x,b,c$. We have $-0.55<b<-0.49$ and $0.6<c<0.7$. Thus $0<b^2<c^2<1<x^2$. The cubic has no rational root, so $x$ is a cubic Pisot unit and $y$ is an irrational member of $\Z[x]\cap(0,1)$. The rational-input results of \cite{AH} are unaffected.

Let $X=(x,b,c)$, with componentwise arithmetic. The image $\tr=\Z[X]\subset\R^3$ is closed under the cyclic shift $\sigma(u,v,w)=(v,w,u)$. The product of coordinates of a nonzero element of $\tr$ is a nonzero integer, its field norm. In particular
\begin{equation}\label{small}
 U\in\tr,\quad |U_1U_2U_3|<1\quad\Longrightarrow\quad U=0.
\end{equation}
\newpage
\sect{2. From digits to divisibility}
Fix $B=x^m$, $m\ge1$. The three coordinates of the remainder orbit are obtained by iterating $U\mapsto X^m U-d_j$ starting at $X-2$. Each iterate lies in $\tr$. The first coordinate stays in $[0,1)$, so $0\le d_j\le B$. The other two stay bounded since multiplication by $b^m$ and $c^m$ contracts. For example, the second is bounded in absolute value by $|b-2|+B/(1-|b|^m)$. Only finitely many unit boxes with integer corners are visited. Two iterates in the same half-open box coincide by \eqref{small} applied to their difference. The deterministic orbit therefore repeats.

Suppose $p$ is an eventual period starting at $k$. Then $x_{k+p}=x_k$, since the difference after $j$ more steps is $B^j(x_{k+p}-x_k)$ and remains bounded. By induction $B^j y-x_j\in\Z[B]$, hence
\[
 (B^p-1)B^ky\in\Z[B].
\]
The polynomial with roots $x^m,b^m,c^m$ is monic with integer coefficients and constant term $\pm1$ by symmetry and $xbc=-1$. Thus $B^{-1}\in\Z[B]$. Cancel $B^k$ and multiply by a geometric sum. Since $y=x-2$, for every positive multiple $P$ of $p$ we obtain
\begin{equation}\label{order}
 (x^{mP}-1)x\in\Z[x^m].
\end{equation}

Suppose now that some $M\ge1$ bounds all least periods for all sufficiently large $m$. Take $P=M!$. For every sufficiently large $n$ we may use \eqref{order} at $m=2n$. Put $Y=\sigma X$, $A=X^{2n}$ and $D=Y^{2n}$. The first-coordinate equality in \eqref{order} lifts to an equality $(A^P-1)X=Q_n(A)$ for some $Q_n\in\Z[t]$, by \eqref{small}. Apply $\sigma$ and subtract. The difference $Q_n(A)-Q_n(D)$ is divisible by $A-D$ in $\tr$, as is $Y(A^P-D^P)$. Subtract the latter and multiply by $D$. There exists $W_n\in\tr$ with
\begin{equation}\label{divide}
 (A-D)W_n=(X-Y)(A^P-1)D.
\end{equation}

The second and third coordinates of $W_n$ tend to $b-c$ and $c-x$. Indeed, for $(u,v)=(b,c)$ or $(c,x)$ the corresponding coordinate is
\[
 (u-v)\frac{(u^2)^{nP}-1}{(u^2/v^2)^n-1},
\]
where both powers tend to zero. Write $r=b^2/x^2$, $d=x-b$ and $a_0=(x^2)^P r$. The first coordinate of \eqref{divide} gives
\[
 (W_n)_1=F_{a_0}(n),\qquad
 F_a(n)=d\,\frac{a^n-r^n}{1-r^n}.
\]
All subsequent identities need hold only for sufficiently large $n$.
\newpage
\sect{3. Removing the growing terms}
The point of using the whole tail of exponents is that a finite number of shifts preserves \eqref{divide} at all indices needed for the argument. Write
\[
 a_j=(x^2)^P r^{j+1},\qquad (\Delta_a s)(n)=s(n+1)-a s(n).
\]
The sequence $a_j$ decreases strictly and $a_P=(b^2)^P r<1$. For $0\le j<P$ there is an element
\[
 U_j=(X^2)^{P-j-1}(Y^2)^{j+1}\in\tr
\]
with first coordinate $a_j$ and second coordinate $(b^2)^{P-j-1}(c^2)^{j+1}<1$. It follows that $a_j\ne1$, since otherwise \eqref{small} would give $U_j-1=0$.

Let $J$ be the first index with $a_J<1$. Then $a_J>r$, since $a_0>r$ and, if $J>0$, $a_{J-1}>1$. Starting with $W^{(0)}_n=W_n$, perform the $J$ operations
\[
 W^{(j+1)}_n=W^{(j)}_{n+1}-U_j W^{(j)}_n,\qquad 0\le j<J.
\]
All the resulting triples are in $\tr$ for sufficiently large $n$. Their second and third coordinates still converge. On first coordinates the operations commute, being polynomials in the shift. The identity
\[
 F_a(n)=d a^n+F_{ar}(n)
\]
shows that $\Delta_a F_a=\Delta_a F_{ar}$. Consequently
\[
 (W^{(J)}_n)_1=(\Delta_{a_{J-1}}\cdots\Delta_{a_0} F_{a_J})(n),
\]
with the empty product interpreted as the identity. Since $r<a_J<1$, we have $F_{a_J}(n)/a_J^n\to d$. Whenever $s(n)/a_J^n\to L$, division of the difference by $a_J^n$ gives $(\Delta_a s)(n)/a_J^n\to(a_J-a)L$. Hence
\[
 \frac{(W^{(J)}_n)_1}{a_J^n}\longrightarrow
 d\prod_{j<J}(a_J-a_j)\ne0.
\]
The first coordinate tends to zero and is eventually nonzero. The other coordinates remain bounded, so the coordinate product tends to zero. This contradicts \eqref{small} and proves Theorem~1.\hfill$\square$

\medskip
This argument excludes an eventual uniform bound. It does not exclude small periods along an infinite sparse subsequence. Integral quotients of recurrence sequences are a classical subject \cite{CZ}. The finite-difference argument here requires no general theorem about their integral values.
\newpage
\sect{4. Integer arithmetic and formal scope}
For completeness, the following verifies the norm step used in the formal proof without invoking an algebraic number theory library. Using $X^3=3X^2-1$, every element of $\tr$ has the form $u+vX+wX^2$ for integers $u,v,w$. Its coordinate product expands to
\begin{align*}
 N(u,v,w)={}&u^3+3u^2v+9u^2w+3uvw+6uw^2\\
             &-v^3-3v^2w+w^3.
\end{align*}
Modulo two the form takes the value one on all seven nonzero triples. If $N=0$, all three coefficients are even. Dividing them by two preserves the zero equation, so descent gives $u=v=w=0$. This proves \eqref{small} and also rules out any nonzero rational polynomial relation of degree below three by clearing denominators.

\medskip
\noindent\textbf{Verification.} The companion Lean project uses Lean 4.37.1 and Mathlib revision \texttt{58f6e1abecd1}. Its theorem \texttt{Cubic.witness} gives the root, the coefficient-ring input, eventual periodicity for every positive power, and the failure of every proposed bound beyond every proposed threshold. The theorem \texttt{Cubic.conjectureOneFalse} negates even the weaker assertion allowing a real bound depending on the base in the totally real cubic case with $q=1$. This suffices to refute the original universal statement. The formal proof allows every preperiod including zero. The witness is strictly inside the unit interval, so the convention at one is immaterial.

\medskip
\noindent\textbf{Scope of the method.} The argument uses the order obstruction and only the even exponents in a putative bounded tail. It does not depend on the general greatest-common-divisor estimates for independent units in \cite{gcd}. No such estimate or convergence of least periods to infinity is asserted here.

\vfill
\noindent\small\textbf{Contributions.} Daniel Cahill directed the research. OpenAI's ChatGPT and Codex developed the mathematical argument, drafted the paper and produced the Lean formalization. No external peer review or priority claim is implied.
\par\medskip\noindent\textbf{AI tools.} OpenAI GPT-6.2 Astra and GPT-6.3 Astra were used in research, proof development, formalization, verification and manuscript writing. The accompanying Lean verification covers the precise formal statements documented in the proof project; independent human peer review is not claimed.
\end{document}